\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=27mm,top=34mm,bottom=27mm]{geometry}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{enumitem}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\bt}{\mathbf t}
\newcommand{\bx}{\mathbf x}
\newcommand{\X}{\mathcal X_{\bt}}
\newcommand{\F}{F_{\bt}}
\newcommand{\stage}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Crq}{\mathcal C_{r,q}}
\newcommand{\Erq}{\mathcal E_{r,q}(V)}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\one}{\mathbf 1}

\newcommand{\PP}{\mathbb P}
\makeatletter
\def\@settitle{\begin{center}\large\bfseries\@title\end{center}}
\def\@setauthors{\begin{center}\normalsize
\authors\par\smallskip
\small Xi'an Jiaotong University\\Xi'an, Shaanxi 710049, China
\end{center}}
\def\section{\@startsection{section}{1}{\z@}{.7\linespacing\@plus\linespacing}{.5\linespacing}{\normalfont\bfseries\centering}}
\makeatother
\title{Stability and Exact Extremal Colourings for the Alon--Frankl--Lov\'asz Bound}
\author{Tianhong Kan, Hongliang Lu and Feihong Yuan}
\date{}
\thanks{Supported by National Key R\&D Program of China under grant No.~2023YFA1010203.}
\begin{document}
\raggedbottom
\begin{abstract}
Fix integers $r,q\ge2$, and put $L=r+q-1$ and $k=\lfloor(n+q-1)/L\rfloor$. The Alon--Frankl--Lov\'{a}sz theorem guarantees a monochromatic matching of size $k$ in every $q$-coloring of $K_n^{(r)}$. We prove a stability theorem and an exact structural characterization of the colorings attaining this bound. If the largest monochromatic matching has size at most $n/L+o(n)$, then changing $o(n^r)$ edge colors produces a threshold coloring: the vertices admit a partition $V_1,\ldots,V_q$ and positive integer thresholds $c_1,\ldots,c_q$ with $\sum_i c_i=L$, $|V_i|\le c_i(k+1)-1$, and every color-$i$ edge meeting $V_i$ in at least $c_i$ vertices. For a prescribed common target $m$ and $n=Lm-q-d$, where $0\le d\le\eta_0m$ and $m$ is sufficiently large, we characterize all colorings avoiding a monochromatic matching of size $m$. The parts have sizes $c_im-1-s_i$ with nonnegative budgets summing to $d$. In each color $i$, the total shortfall from the threshold over any matching is at most $s_i$. Taking $m=k+1$ gives the extremal colorings in every residue class of $n$. In this case it suffices to test matchings of at most $L$ edges, and every extremal coloring differs from a threshold coloring on $O_{r,q}(n^{r-1})$ edges. For unequal targets we characterize the colorings avoiding all targets up to a linear deficiency below the Ramsey number. At the critical order, raising every target by $u$ gives a sharp transition in the worst number of recolorings needed to recover a critical coloring. This number has order $un^{r-1}$ if the two largest distinct targets differ by more than $Lu$, and order $n^r$ otherwise, with the gap taken to be infinite for equal targets.
\end{abstract}
\maketitle
\section{Introduction and main results}
The Alon--Frankl--Lov\'asz theorem determines the largest size of a monochromatic matching guaranteed in every coloring of a complete uniform hypergraph. In this paper we explore which colorings attain this bound, and how close to them must a coloring be if its largest monochromatic matching is only slightly larger.

For a positive integer $a$, write $[a]=\{1,\ldots,a\}$, and let $\binom Vr$ denote the family of $r$-element subsets of $V$. An $r$-graph is an $r$-uniform hypergraph, and $K_n^{(r)}$ is the complete $r$-graph on $n$ vertices. A matching is a set of pairwise vertex-disjoint edges; its size is its number of edges. Write $\nu(H)$ for the maximum size of a matching in $H$. For a coloring $\chi:\binom Vr\to[q]$, let $H_i=H_i(\chi)$ be the spanning $r$-graph with edge set $\chi^{-1}(i)$. Throughout, $r,q\ge2$ are fixed and $n=|V|\ge r$. Put
\begin{equation}\label{eq:parameters}
 L=r+q-1,\qquad k=\left\lfloor\frac{n+q-1}{L}\right\rfloor,\qquad m=k+1,\qquad D=Lm-q-n.
\end{equation}
The definition of $k$ gives
\begin{equation}\label{eq:range}
 Lk-q+1\le n\le Lk+r-1,\qquad 0\le D\le L-1.
\end{equation}
The Alon--Frankl--Lov\'{a}sz theorem \cite[Theorem~1.1]{AFL} asserts that
\begin{equation}\label{eq:AFL}
 \max_{i\in[q]}\nu(H_i)\ge k.
\end{equation}
This bound is sharp for every $n\ge r$. We call a coloring \emph{extremal} if equality holds, equivalently if $\nu(H_i)\le k$ for every $i$.

The bound has an equivalent Ramsey formulation. For $s\ge2$, let $R_q^{(r)}(s)$ be the least $N$ such that every $q$-coloring of $K_N^{(r)}$ contains a monochromatic matching of size $s$. This is also the least $N$ for which the Kneser hypergraph on $\binom{[N]}r$, whose edges consist of $s$ pairwise disjoint $r$-sets, has chromatic number greater than $q$. For $s=2$ this is the problem posed by Kneser~\cite{Kneser} and solved by Lov\'asz~\cite{Lovasz}. Erd\H{o}s~\cite{Erdos} conjectured the general formula
\[
 R_q^{(r)}(s)=rs+(q-1)(s-1)=Ls-q+1.
\]
For $r=2$, this is the equal-target case of the matching Ramsey theorem of Cockayne and Lorimer~\cite{CL}. Alon, Frankl and Lov\'asz~\cite{AFL} proved the formula for all $r$.

In our notation, $n=R_q^{(r)}(m)-1-D$. Thus $D=0$ corresponds to the largest order for which a coloring can avoid a monochromatic matching of size $m$. Alon, Frankl and Lov\'asz~\cite[Section~7, remark~(3)]{AFL} already observed that optimal colorings at this order need not be unique. Gishboliner, Glock, Michaeli and Sgueglia~\cite[Section~4]{GGMS} asked for a characterization of the extremal colorings and for a stability theorem in terms of the number of edges that must be recolored. We prove the stability statement and characterize the extremal colorings for all sufficiently large $n$ in every residue class modulo $L$.

\subsection{Threshold colorings}
The constructions of Gishboliner, Glock, Michaeli and Sgueglia~\cite[Section~4]{GGMS} assign a vertex class and a positive integer threshold to each color. We specify the integer part sizes precisely, since rounding affects the equality cases. Set
\begin{equation}\label{eq:C}
\Crq=\left\{c\in\mathbb Z_{>0}^q:\sum_i c_i=L\right\}.
\end{equation}
Every such vector satisfies
\begin{equation}\label{eq:ci}
1\le c_i\le r,\qquad\sum_i(c_i-1)=r-1.
\end{equation}
The upper bound follows from $c_j\ge1$ for the other $q-1$ coordinates.
\begin{definition}\label{def:threshold}
Let $\Erq$ be the family of colorings $\psi$ for which there are $c\in\Crq$ and a partition into possibly empty parts $V=V_1\sqcup\cdots\sqcup V_q$ such that
\begin{equation}\label{eq:threshold}
|V_i|\le c_i m-1,\qquad \psi(e)=i\ \Longrightarrow\ |e\cap V_i|\ge c_i.
\end{equation}
\end{definition}
A color $i$ with $|e\cap V_i|\ge c_i$ is \emph{eligible} for $e$. Each edge may be assigned any of its eligible colors; no compatibility condition is imposed on different edges.

\begin{proposition}
For every $c\in\Crq$, there is a threshold coloring with threshold vector $c$. In particular, $\Erq\ne\varnothing$.
\end{proposition}
\begin{proof}
The capacities $u_i=c_i m-1$ are nonnegative integers with sum $Lm-q=n+D\ge n$. We may therefore partition $V$ into parts $V_i$ of sizes at most $u_i$. If an edge $e$ had no eligible color, then
\[
r=\sum_{i=1}^q|e\cap V_i|\le\sum_{i=1}^q(c_i-1)=r-1,
\]
a contradiction. Assigning each edge an eligible color gives the desired coloring. In particular, we may take $c=(1,\ldots,1,r)$.
\end{proof}

\begin{proposition}
Every coloring in $\Erq$ is extremal.
\end{proposition}
\begin{proof}
Let $\psi\in\Erq$ and fix a partition and thresholds witnessing \eqref{eq:threshold}. Each edge of a color-$i$ matching $M$ uses at least $c_i$ vertices of $V_i$. Disjointness gives $c_i|M|\le |V_i|\le c_i m-1$, so $|M|\le m-1=k$. Taking the maximum over all colors and applying \eqref{eq:AFL} proves the proposition.
\end{proof}

For any partition in Definition~\ref{def:threshold}, set $u_i=c_i m-1$. Then
\begin{equation}\label{eq:partsize}
0\le u_i-|V_i|\le D,\qquad |V_i|=\frac{c_i n}{L}+O_{r,q}(1).
\end{equation}
The first assertion follows because the nonnegative capacity deficits sum to $D$; the second follows from $m=n/L+O_{r,q}(1)$.
\subsection{Results for a common target}
For two colorings $\chi,\psi$ on the same vertex set $V$, define
\[\begin{aligned}
\dist(\chi,\psi)&=|\{e\in\tbinom Vr:\chi(e)\ne\psi(e)\}|,\end{aligned}\]
\[\begin{aligned}\dist(\chi,\Erq)&=\min_{\psi\in\Erq}\dist(\chi,\psi).\end{aligned}\]

\begin{theorem}[Edge-edit stability]\label{thm:stability}
For every $\varepsilon>0$, there are $\mu=\mu(r,q,\varepsilon)>0$ and $n_0=n_0(r,q,\varepsilon)$ such that every coloring $\chi:\binom Vr\to[q]$ with $n\ge n_0$ and
\[
\nu(H_i)\le(1+\mu)\frac nL\qquad(i\in[q])
\]
satisfies $\dist(\chi,\Erq)\le\varepsilon n^r$.
\end{theorem}
Equivalently, for a sequence with $n\to\infty$,
\[
\max_i\nu(H_i)\le n/L+o(n)\quad\Longrightarrow\quad\dist(\chi,\Erq)=o(n^r).
\]

We next prescribe the common target $m$ independently of $n$. Write $d=R_q^{(r)}(m)-1-n$. Then
\[
 k=m-1-\left\lfloor d/L\right\rfloor.
\]
Thus avoiding a monochromatic matching of size $m$ is equivalent to extremality for $0\le d<L$. For larger $d$ the same avoidance condition allows larger matching numbers.

Fix $c\in\Crq$ and a partition $V=W_1\sqcup\cdots\sqcup W_q$. A color-$i$ edge is \emph{violating} if it belongs to
\[
 F_i=\{e\in E(H_i): |e\cap W_i|<c_i\}.
\]
Write $x_+=\max\{x,0\}$. For a color-$i$ edge $e$ and a matching $M$ in $H_i$, define
\[
 \delta_i(e)=(c_i-|e\cap W_i|)_+,\qquad
 \operatorname{def}_i(M;W_i)=\sum_{e\in M}\delta_i(e)
 =\sum_{e\in M\cap F_i}(c_i-|e\cap W_i|).
\]
\begin{theorem}[A common target below the Ramsey number]\label{thm:A}
There exist $\eta_0>0$ and $m_0$ depending only on $r,q$ such that the following holds for all integers $m\ge m_0$ and $0\le d\le\eta_0m$. Let $n=Lm-q-d$. A coloring satisfies $\nu(H_i)<m$ for every $i$ if and only if there are $c\in\Crq$, a partition $(W_i)_{i=1}^q$ of $V$ and nonnegative integers $s_i$ such that
\begin{equation}\label{eq:exactparts}
 |W_i|=c_i m-1-s_i\quad(i\in[q]),\qquad \sum_{i=1}^q s_i=d,
\end{equation}
and for every $i\in[q]$,
\begin{equation}\label{eq:budget}
 \operatorname{def}_i(M;W_i)\le s_i\qquad\text{for every matching $M$ in $H_i$}.
\end{equation}
It suffices to test matchings of at most $s_i+1$ edges in $F_i$. Sufficiency holds for every $n\ge r$ whenever such a partition exists.
\end{theorem}

\begin{corollary}[Exact normal form for extremal colorings]\label{cor:exact}
There exists $n_{\mathrm{ex}}=n_{\mathrm{ex}}(r,q)$ such that for $n\ge n_{\mathrm{ex}}$, a coloring is extremal if and only if it admits the representation in \eqref{eq:exactparts}--\eqref{eq:budget} with $m=k+1$ and $d=D$ as in \eqref{eq:parameters}. For each $i$ it suffices to test matchings of at most $s_i+1\le L$ violating edges. The sufficient condition holds for all $n\ge r$.
\end{corollary}
\begin{proof}
By \eqref{eq:range}, $0\le D\le L-1\le\eta_0(k+1)$ for sufficiently large $n$. By \eqref{eq:AFL}, extremality is equivalent to $\nu(H_i)<k+1$ for every $i$. Apply Theorem~\ref{thm:A} with $m=k+1$ and $d=D$. The test bound follows from $s_i+1\le D+1\le L$, and sufficiency uses no lower bound on $n$ beyond $n\ge r$.
\end{proof}
The number of violating edges need not be bounded. Neither the thresholds nor the partition need be unique.

At $D=0$, the budget condition forbids every violating edge. For general $D$, there is a set of at most $rD$ vertices meeting every violating edge, and an exact extremizer satisfies
\[
\dist(\chi,\Erq)\le rD\binom{n-1}{r-1}=O_{r,q}(n^{r-1})
\]
for sufficiently large $n$. These statements and the examples showing the need for nonzero budgets and small-order exceptions are proved in Section~\ref{sec:examples}.

\subsection{Unequal targets and a stability transition}
For a vector $\bt=(t_1,\ldots,t_q)$ of integers $t_i\ge2$, let $m=\max_i t_i$ and let $R(\bt)$ be the least order at which every coloring has $\nu(H_i)\ge t_i$ for some $i$. Alon, Frankl and Lov\'asz~\cite[Corollary~1.2 and Section~7, remark~(1)]{AFL} proved that
\begin{equation}\label{asymR}
 R(\bt)=(r-1)m+1+\sum_{i=1}^q(t_i-1).
\end{equation}
For $r=2$ this is the matching Ramsey theorem of Cockayne and Lorimer~\cite{CL}. When all targets equal $m$, the next result reduces to Theorem~\ref{thm:A}.
\begin{theorem}[Unequal matching targets]\label{thm:B}
There exist $\eta>0$ and $m_0$ depending only on $r,q$ such that, for $m=\max_i t_i\ge m_0$, any integer $0\le d\le\eta m$ and $n=R(\bt)-1-d$, a coloring satisfies $\nu(H_i)<t_i$ for every $i$ if and only if there are $c\in\Crq$, a partition $(W_i)$ of $V$ and nonnegative integers $s_i$ satisfying
\begin{equation}\label{struct}
 |W_i|=c_it_i-1-s_i,\qquad
 \sum_i s_i+\sum_i(c_i-1)(m-t_i)=d
\end{equation}
and, for every $i$ and every matching $K$ in $H_i$,
\begin{equation}\label{asymdef}
 \operatorname{def}_i(K;W_i)\le s_i.
\end{equation}
It suffices to test at most $s_i+1$ disjoint violating edges of color $i$. Only the largest target needs to be sufficiently large.
\end{theorem}
At $d=0$, \eqref{struct} forces $c_i=1$ whenever $t_i<m$. The cost of increasing a threshold for such a color depends on how far its target lies below $m$.
We now fix $n=R(\bt)-1$ and ask how many edges must be recolored to recover a critical coloring if each target increases by $u$. Write
\[
 g=\min_{i:\,t_i<m}(m-t_i),\qquad \min\varnothing=\infty.
\]
Thus $g$ measures the gap between the two largest \emph{distinct} targets. Since at least one target equals $m$, \eqref{asymR} gives $rm\le rm+q-2\le n\le Lm-q$. In particular $m=\Theta_{r,q}(n)$ uniformly over the targets.

On a fixed vertex set of size $n$ put $\nu_i(\chi)=\nu(H_i(\chi))$ and $\X=\{\psi:\nu_i(\psi)<t_i\text{ for all }i\}$. We keep the color labels and their prescribed targets fixed.
A coloring in $\X$ is \emph{critical}. Call $\chi$ \emph{admissible} for $u$ if $\nu_i(\chi)<t_i+u$ for all $i$. The largest distance of such a coloring from the critical family is
\[
 \F(u)=\max_{\chi\text{ admissible for }u}\ \min_{\psi\in\X}\dist(\chi,\psi).
\]

\begin{theorem}[Asymmetric stability]\label{thm:D}
For fixed $r,q$ and all sufficiently large $m$, uniformly over the targets and integers $1\le u\le n$,
\begin{equation}\label{main}
 \F(u)=\begin{cases}
 \Theta_{r,q}(un^{r-1})&\text{if }g>Lu,\\
 \Theta_{r,q}(n^r)&\text{if }g\le Lu.
 \end{cases}
\end{equation}
In the first case, if $u\le\rho m$ for a sufficiently small $\rho=\rho(r,q)>0$, every admissible coloring can be repaired by changing only edges meeting a set of at most $(r+1)Lu$ vertices.
\end{theorem}
\subsection{Related work and proof strategy}
\emph{Critical colorings of graphs.}
Xu, Yang and Zhang~\cite[Theorem~2]{XYZ} characterized the critical colorings for graph matching Ramsey numbers, allowing different target sizes in different colors. For a common target $m=k+1$, their description coincides with the case $r=2$, $D=0$ of Corollary~\ref{cor:exact}. Up to a permutation of the colors, the only threshold vector is $(2,1,\ldots,1)$. The first part induces a clique of order $2k+1$ in color~1. Each remaining part has size $k$ and induces a clique in its own color. Edges from the first part to any smaller part must take the color of that smaller part, whereas edges between two smaller parts may take either of their colors. Proposition~\ref{prop:budget} shows that already one vertex below this critical order there are extremal colorings outside the threshold family.

\emph{Robustness of the matching bound.}
Gishboliner, Glock, Michaeli and Sgueglia~\cite[Theorems~1.2 and~1.3]{GGMS} proved an approximate AFL bound for almost complete $r$-graphs and transferred it to sparse random $r$-graphs. In the graph case, Keevash and Michaeli~\cite[Theorem~1.1]{KM} showed that every $q$-coloring of a graph of order at least $R_q^{(2)}(m)+7(q+1)(s-1)$ whose complement contains no $K_{s,s}$ admits a monochromatic matching of size $m$. Niu and Wang~\cite{NW} determined the exact Ramsey number for unequal matching targets under the same restriction on the complement. Liu, Turevskii, Wang and Yan~\cite[Theorem~1.2]{LTWY} proved that, for some $\rho=\rho(r,q)>0$, the exact bound \eqref{eq:AFL} holds for all sufficiently large $r$-graphs of minimum vertex degree at least $(1-\rho)\binom{n-1}{r-1}$. These results ask how much of the host can be lost while retaining a large monochromatic matching. In Theorem~\ref{thm:stability} the host is complete, and the question is how many edges must be recolored to recover a threshold coloring.

\emph{Proof strategy.} The proof has two stages. In the stability stage, weak regularity and fractional matching duality associate a vector of covering weights with each cluster. Near equality in the AFL bound forces almost all these vectors to lie near the axis points $e_i/c_i$, with proportions $c_i/L$. These clusters give the required vertex partition; a small adjustment enforces its exact capacity bounds.

The exact stage begins with this approximate partition. Removing a small set of exceptional vertices leaves cores in which the number of edges of an incorrect color through any vertex is $o(n^{r-1})$. Each exceptional vertex is assigned a color that occurs on a positive proportion of its baseline links to the cores. A switching argument then completes any prescribed matching of size $o(m)$ whenever the relevant capacity inequality fails. Applying this argument first to the empty matching gives the exact part capacities, and applying it to matchings of violating edges gives the deficit budgets.

Our approach builds on the convex compression and integer rigidity arguments of Liu, Turevskii, Wang and Yan~\cite[Lemmas~4.2 and~4.3]{LTWY}. Their switching and completion arguments~\cite[Lemmas~4.4 and~4.5]{LTWY} are the starting point for Section~4. In Lemma~\ref{lem:completion} we preserve a prescribed matching of size $o(m)$. This allows us to test the total deficit of several disjoint violating edges at once. This proves Theorem~\ref{thm:A} by a contradiction argument with $d=o(m)$. In Section~\ref{sec:unequal} we add auxiliary vertices to equalize the targets and then recover the original budgets, proving Theorem~\ref{thm:B}. Section~\ref{sec:gap} determines when increasing the targets permits a change of thresholds.

The compactness argument in Section~2 uses the weak convergence results in Billingsley~\cite[Theorems~2.1, 5.1 and~5.2]{Billingsley} and the convexity results in Rockafellar~\cite[Sections~11 and~17]{Rockafellar}, stated here as Lemmas~\ref{lem:portmanteau}--\ref{lem:supporting}. For the fractional matching duality in \eqref{eq:duality} and the greedy lifting argument of Lemma~\ref{lem:lift}, see K\"uhn, Osthus and Townsend~\cite[Proposition~2.1 and the proof of Lemma~5.6]{KOT}.

We write $\one=(1,\ldots,1)$ and $e_i$ for the $i$th coordinate vector. The support of a probability measure is its closed topological support. All asymptotic statements keep $r,q$ fixed. A partition may have empty parts unless nonemptiness is explicitly required. For a partition $A_1,\ldots,A_q$ and an edge $e$, the vector $(|e\cap A_1|,\ldots,|e\cap A_q|)$ is the \emph{profile} of $e$.
\section{Rigidity of near-critical covering weights}
The following finite statement is the only rigidity input used in the stability proof. It says that near-optimal covering weights concentrate near a finite collection of axis points with integer reciprocals. The compactness argument below proves the required uniform finite statement without providing an explicit bound on its parameters.

We first record four standard results used in the proof of Lemma~\ref{lem:clustering}. All measures below are Borel probability measures on a metric space.
\begin{lemma}[Portmanteau theorem~{\cite[Theorem~2.1]{Billingsley}}]\label{lem:portmanteau}
Let $(\mu_h)_{h\ge1}$ and $\mu$ be Borel probability measures on a metric space $X$. If $\mu_h\Rightarrow\mu$, then the following statements hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every bounded continuous function $f:X\to\mathbb R$,
\[
\int_X f\,d\mu_h\longrightarrow\int_X f\,d\mu.
\]
\item For every open set $G\subseteq X$,
\[
\liminf_{h\to\infty}\mu_h(G)\ge\mu(G).
\]
\item For every closed set $F\subseteq X$,
\[
\limsup_{h\to\infty}\mu_h(F)\le\mu(F).
\]
\item For every Borel set $A\subseteq X$ with $\mu(\partial A)=0$,
\[
\mu_h(A)\longrightarrow\mu(A).
\]
\end{enumerate}
\end{lemma}

In particular, part~\textup{(ii)} says that a fixed open neighbourhood having positive $\mu$-measure must also have measure bounded away from zero under $\mu_h$ for all sufficiently large $h$. Part~\textup{(iv)} allows us to pass to the limit on sets whose boundaries have zero limiting measure.

\begin{lemma}[Prokhorov's theorem~{\cite{Prokhorov}, \cite[Theorems~5.1 and~5.2]{Billingsley}}]\label{lem:prokhorov}
Let $X$ be a Polish space (that is, a separable completely metrizable space), and let $\mathcal M$ be a family of Borel probability measures on $X$. The family $\mathcal M$ is called \emph{tight} if, for every $\varepsilon>0$, there is a compact set $K_\varepsilon\subseteq X$ such that
\[
\mu(K_\varepsilon)\ge1-\varepsilon\qquad\text{for every }\mu\in\mathcal M.
\]
Then $\mathcal M$ is tight if and only if it is relatively compact in the topology of weak convergence. In particular, every sequence in a tight family has a weakly convergent subsequence, whose limit is a Borel probability measure on $X$.
\end{lemma}

\begin{lemma}[Carath\'{e}odory's theorem~{\cite{Caratheodory}, \cite[Theorem~17.1]{Rockafellar}}]\label{lem:caratheodory}
Let $S\subseteq\mathbb R^q$ and let $x\in\conv S$. Then there are
$p\le q+1$ points $x_1,\ldots,x_p\in S$ and positive real numbers
$\lambda_1,\ldots,\lambda_p$ such that
\[
x=\sum_{j=1}^p\lambda_jx_j,\qquad
\sum_{j=1}^p\lambda_j=1.
\]
If $S$ is contained in an affine subspace of dimension at most $d$,
then one may take $p\le d+1$.
\end{lemma}

\begin{lemma}[Supporting hyperplane theorem~{\cite[Section~2.5.2]{BV}}]\label{lem:supporting}
Let $C\subseteq\mathbb R^q$ be a nonempty closed convex set and let
$u\in\partial C$. Then there is a nonzero vector $a\in\mathbb R^q$
such that
\[
\langle a,x-u\rangle\le0\qquad\text{for every }x\in C.
\]
Thus the hyperplane
\[
H=\{x\in\mathbb R^q:\langle a,x\rangle=\langle a,u\rangle\}
\]
contains $u$ and supports $C$.
\end{lemma}

The next lemma uses the convex compression and integer-threshold argument of Liu, Turevskii, Wang and Yan~\cite{LTWY}. We apply these ideas to the support of a weak limit of empirical measures.

\begin{lemma}[Robust cover clustering]\label{lem:clustering}
For every $\alpha>0$ there is $\delta>0$ such that the following holds. Let $t$ be a positive integer and let $z_1,\ldots,z_t\in[0,1]^q$ satisfy
\begin{equation}\label{eq:avg}
\frac1t\sum_{v=1}^t z_v^{(i)}\le\frac1L+\delta\qquad(i\in[q]).
\end{equation}
For independent uniform indices $v_1,\ldots,v_r\in[t]$, sampled with replacement, suppose that
\begin{equation}\label{eq:failure}
\PP\left(\max_i\sum_{a=1}^r z_{v_a}^{(i)}<1\right)\le\delta.
\end{equation}
Put $\kappa=1/(4r^2)$. There is $c\in\Crq$ such that the sets
\[
I_i=\{v:\|z_v-e_i/c_i\|_\infty<\kappa\},\qquad
I_0=[t]\setminus\bigcup_{i=1}^q I_i
\]
form a partition of $[t]$ and satisfy
\begin{equation}\label{eq:cluster}
\left|\frac{|I_i|}{t}-\frac{c_i}{L}\right|\le\alpha\quad(i\in[q]),\qquad |I_0|\le\alpha t.
\end{equation}
\end{lemma}
\begin{proof}
Suppose the lemma fails for some fixed $\alpha>0$. For every positive integer $h$, choose a counterexample to the lemma with $\delta=1/h$. Denote its number of vectors by $t_h$ and its vectors by $z_{h,1},\ldots,z_{h,t_h}$. Define the empirical probability measure
\[
\sigma_h=\frac1{t_h}\sum_{v=1}^{t_h}\delta_{z_{h,v}},
\]
where $\delta_z$ is the unit point mass at $z$. We first verify
that $\sigma_h$ is a Borel probability measure. For every Borel
set $A\subseteq[0,1]^q$,
\[
\sigma_h(A)=\frac1{t_h}\sum_{v=1}^{t_h}
\delta_{z_{h,v}}(A)
=\frac1{t_h}\bigl|\{v\in[t_h]:z_{h,v}\in A\}\bigr|.
\]
In particular, $\sigma_h(A)\ge0$ and
\[
\sigma_h([0,1]^q)=\frac1{t_h}\sum_{v=1}^{t_h}1=1.
\]
Moreover, if $A_1,A_2,\ldots$ are pairwise disjoint Borel sets,
then, using the countable additivity of each Dirac measure and
interchanging a finite sum with a series of nonnegative terms,
\[
\begin{aligned}
\sigma_h\left(\bigcup_{j=1}^{\infty}A_j\right)
&=\frac1{t_h}\sum_{v=1}^{t_h}
  \delta_{z_{h,v}}\left(\bigcup_{j=1}^{\infty}A_j\right)\\
&=\frac1{t_h}\sum_{v=1}^{t_h}\sum_{j=1}^{\infty}
  \delta_{z_{h,v}}(A_j)\\
&=\sum_{j=1}^{\infty}\frac1{t_h}\sum_{v=1}^{t_h}
  \delta_{z_{h,v}}(A_j)
=\sum_{j=1}^{\infty}\sigma_h(A_j).
\end{aligned}
\]
Thus $\sigma_h$ is nonnegative, has total mass one, and is
countably additive; hence it is a Borel probability measure on
$[0,1]^q$. Notice that repeated vectors are counted with their
multiplicities in this empirical measure. Let $X=[0,1]^q$ and let
$\mathcal M=\{\sigma_h:h\ge1\}$. Since $X$ is compact, it is a
Polish space. Moreover, $\mathcal M$ is tight: for every
$\varepsilon>0$, we may take the compact set
$K_\varepsilon=X$, and then
\[
\sigma_h(K_\varepsilon)=\sigma_h(X)=1\ge1-\varepsilon
\qquad\text{for every }h.
\]
Thus Lemma~\ref{lem:prokhorov} applies to $\mathcal M$ and yields a
weakly convergent subsequence. Relabelling this subsequence, we
may assume that
\[
\sigma_h\Rightarrow\sigma
\]
for some Borel probability measure $\sigma$ on $[0,1]^q$.
Write $S=\supp\sigma$ for its closed support.

\smallskip
\noindent\emph{Step 1: an exact covering condition on the support.}
For each $i\in[q]$, define the coordinate function
\[
Z^{(i)}:[0,1]^q\longrightarrow[0,1],\qquad
Z^{(i)}(z)=z^{(i)},
\]
where $z=(z^{(1)},\ldots,z^{(q)})$. The function $Z^{(i)}$ is
bounded and continuous, being the projection onto the $i$th
coordinate. By the definition of $\sigma_h$ and the average-weight
assumption \eqref{eq:avg},
\[
\begin{aligned}
\int_{[0,1]^q} Z^{(i)}(z)\,d\sigma_h(z)
&=\int_{[0,1]^q}Z^{(i)}(z)\,d\left(\frac1{t_h}
  \sum_{v=1}^{t_h}\delta_{z_{h,v}}\right)(z)\\
&=\frac1{t_h}\sum_{v=1}^{t_h}
  \int_{[0,1]^q}Z^{(i)}(z)\,d\delta_{z_{h,v}}(z)\\
&=\frac1{t_h}\sum_{v=1}^{t_h}z_{h,v}^{(i)}
\le\frac1L+\frac1h.
\end{aligned}\]
Weak convergence, or equivalently part~\textup{(i)} of Lemma~\ref{lem:portmanteau}, therefore gives
\begin{equation}\label{eq:int}
\int_{[0,1]^q}Z^{(i)}(z)\,d\sigma(z)\le\frac1L
\qquad(i\in[q]).
\end{equation}

We next claim that every $r$-tuple of points of $S$ 
   $\{z_1,\ldots,z_r\}$, with repetitions allowed, satisfies
\begin{equation}\label{eq:supportcover}
\max_{i\in[q]}\sum_{a=1}^r z_a^{(i)}\ge1
.
\end{equation}
Suppose to the contrary that there are $z_1,\ldots,z_r\in S$ such that
\[
\max_{i\in[q]}\sum_{a=1}^r z_a^{(i)}<1.
\]
The function
\[
F(y_1,\ldots,y_r)=
\max_{i\in[q]}\sum_{a=1}^r y_a^{(i)},
\qquad y_a\in[0,1]^q,
\]
is continuous, since each coordinate projection $Z^{(i)}$ is
continuous and the maximum is over finitely many coordinates.
Hence there are relative open neighbourhoods $U_a$ of $z_a$ in
$[0,1]^q$ such that
\[
F(y_1,\ldots,y_r)<1
\quad\text{whenever }y_a\in U_a\text{ for all }a\in[r].
\]
Since each $z_a$ belongs to $S=\supp\sigma$, every open neighbourhood of $z_a$ has positive $\sigma$-measure. Thus
\[
\sigma(U_a)>0\qquad(a\in[r]).
\]
Applying part~\textup{(ii)} of Lemma~\ref{lem:portmanteau} to each open set $U_a$, we obtain
\[
\liminf_{h\to\infty}\sigma_h(U_a)\ge\sigma(U_a)>0.
\]
To make the sampling probability explicit, observe that
\[
\begin{aligned}
\sigma_h(U_a)
&=\frac1{t_h}\sum_{v=1}^{t_h}
  \delta_{z_{h,v}}(U_a)\\
&=\frac1{t_h}
  \bigl|\{v\in[t_h]:z_{h,v}\in U_a\}\bigr|\\
&=\mathbb P(z_{h,v_a}\in U_a),
\end{aligned}
\]
since $v_a$ is uniform on $[t_h]$. Thus, for each $a$, there is
$\rho_a>0$ such that
$\mathbb P(z_{h,v_a}\in U_a)=\sigma_h(U_a)\ge\rho_a$
for all sufficiently large $h$. The indices $v_1,\ldots,v_r$
are sampled independently with replacement. Hence the events
$\{z_{h,v_a}\in U_a\}$ are independent, and
\[
\begin{aligned}
&\mathbb P\bigl(z_{h,v_a}\in U_a
  \text{ for every }a\in[r]\bigr)\\
&\qquad=\prod_{a=1}^r
  \mathbb P(z_{h,v_a}\in U_a)
 =\prod_{a=1}^r\sigma_h(U_a)\\
&\qquad\ge\prod_{a=1}^r\rho_a>0.
\end{aligned}
\]
Every outcome in this event satisfies $F(z_{h,v_1},\ldots,z_{h,v_r})<1$, and hence is a failure of the covering condition in \eqref{eq:failure}. It follows that the failure probability is bounded below by the positive constant $\prod_a\rho_a$, independently of sufficiently large $h$. This contradicts \eqref{eq:failure}, whose right-hand side is $1/h\to0$. The argument does not require the support points $z_a$ to be distinct: sampling is with replacement, so the displayed product formula remains valid when some of the neighbourhoods or their centres coincide. This proves \eqref{eq:supportcover}.

\emph{Step 2: the covering condition forces integer thresholds.} 
Let $C=\conv S$. As the support of a probability measure on the compact cube $[0,1]^q$, the set $S$ is nonempty and compact. To see that $C$ is compact (see also \cite[Theorem~17.2]{Rockafellar}), let
\[
\Delta_q=\left\{\lambda\in[0,1]^{q+1}:\sum_{j=1}^{q+1}\lambda_j=1\right\}.
\]
By Lemma~\ref{lem:caratheodory}, allowing zero coefficients, $C$ is the image of the compact set $\Delta_q\times S^{q+1}$ under the continuous map
\[
(\lambda,x_1,\ldots,x_{q+1})\longmapsto\sum_{j=1}^{q+1}\lambda_j x_j.
\]
The function $f(x)=\max_{i\in[q]}x^{(i)}$ is continuous as the maximum of finitely many continuous coordinate functions. By the extreme value theorem, $f$ attains its minimum on $C$. Choose $u\in C$ such that
\[
\max_{i\in[q]}u^{(i)}=f(u)=\min_{x\in C}f(x).
\]
The barycentre $\bar z=\int z\,d\sigma(z)$ belongs to $C$, since
$C$ is closed and convex and contains the support of $\sigma$.
By \eqref{eq:int}, its $i$th coordinate is
$\bar z^{(i)}=\int Z^{(i)}(z)\,d\sigma(z)\le1/L$.
Minimality of $u$ then gives
$\max_i u^{(i)}\le\max_i\bar z^{(i)}\le1/L$. Thus
\begin{equation}\label{eq:u}
u^{(i)}\le1/L\qquad(i\in[q]).
\end{equation}
We now show that $u$ is a convex combination of at most $q$
points of $S$. If the affine dimension of $C$ is at most $q-1$,
this follows directly from Lemma~\ref{lem:caratheodory}.
Suppose instead that $C$ has dimension $q$. We first claim that
$u\in\partial C$. Indeed, if $u$ were an interior point, then
$u-\varepsilon\one\in C$ for all sufficiently small
$\varepsilon>0$. This would give
\[
\max_i(u^{(i)}-\varepsilon)=\max_i u^{(i)}-\varepsilon
<\max_i u^{(i)},
\]
contrary to the choice of $u$. By Lemma~\ref{lem:supporting},
there is a supporting hyperplane $H$ of $C$ through $u$.
Apply Lemma~\ref{lem:caratheodory} first to obtain a finite
convex representation
\[
u=\sum_{j=1}^{p_0}\theta_jx_j,\qquad
x_j\in S,\quad \theta_j>0,\quad\sum_j\theta_j=1.
\]
Write $H=\{x:\langle a,x\rangle=\langle a,u\rangle\}$,
with $C$ contained in the half-space
$\langle a,x\rangle\le\langle a,u\rangle$. Since each
$x_j\in S\subseteq C$, we have
$\langle a,x_j\rangle\le\langle a,u\rangle$. On the other hand,
\[
\langle a,u\rangle
=\sum_j\theta_j\langle a,x_j\rangle.
\]
A convex combination with strictly positive coefficients of
numbers all at most $\langle a,u\rangle$ can equal
$\langle a,u\rangle$ only if every one of those numbers equals
$\langle a,u\rangle$. Therefore every $x_j$ in this representation
belongs to $S\cap H$. In particular, these points remain in $S$;
the supporting-hyperplane argument only places them in $H$ as
well. The face $C\cap H$ has affine dimension at most $q-1$,
so a second application of Lemma~\ref{lem:caratheodory}, now
within $H$, represents $u$ using at most $q$ points of $S\cap H$.
Thus, in either case, omitting zero coefficients, we have
\begin{equation}\label{eq:caratheodory}
u=\sum_{j=1}^p\lambda_jw_j,\qquad p\le q,\quad w_j\in S,\quad\lambda_j>0,\quad\sum_j\lambda_j=1.
\end{equation}
Set $b_j=\lceil L\lambda_j\rceil-1$, a nonnegative integer strictly smaller than $L\lambda_j$. If $\sum_j b_j\ge r$, choose integers $0\le a_j\le b_j$ with $\sum_j a_j=r$. Apply \eqref{eq:supportcover} to $a_j$ copies of each $w_j$. For some coordinate $\ell$,
\[
1\le\sum_j a_jw_j^{(\ell)}
<\sum_j L\lambda_jw_j^{(\ell)}=Lu^{(\ell)}\le1,
\]
a contradiction. The middle inequality is strict because every $a_j<L\lambda_j$, all coordinates are nonnegative, and the first sum has a positive term. Therefore
\begin{equation}\label{eq:ceil}
r-1\ge\sum_jb_j=\sum_j\lceil L\lambda_j\rceil-p\ge L-p\ge L-q=r-1.
\end{equation}
Equality holds throughout. Hence $p=q$ and $\sum_j\lceil L\lambda_j\rceil=\sum_jL\lambda_j$, so every $c_j:=L\lambda_j$ is a positive integer. Their sum is $L$.

\emph{Step 3: identify the support and its masses.} For each $j$, the profile $c-\one+e_j$ is nonnegative and has sum $r$. By \eqref{eq:supportcover}, some coordinate $\ell_j$ satisfies
\begin{equation}\label{eq:axis}
1\le Lu^{(\ell_j)}-\sum_{a\ne j}w_a^{(\ell_j)}\le1.
\end{equation}
Equality throughout gives $Lu^{(\ell_j)}=1$ and
$w_a^{(\ell_j)}=0$ for $a\ne j$.
Since $Lu^{(\ell_j)}=\sum_a c_aw_a^{(\ell_j)}$,
it also gives $c_jw_j^{(\ell_j)}=1$. The coordinates $\ell_j$ are all distinct: if $\ell_j=\ell_a$ with $j\ne a$, the latter equality for $j$ contradicts the zero forced by the equality for $a$. Since $j\mapsto\ell_j$ is a permutation of $[q]$, relabel the selected support points and their associated integers so that $\ell_j=j$. All $q$ coordinates have been used, and therefore
\[
w_j=e_j/c_j\qquad(j\in[q]).
\]
For any $z\in S$, apply \eqref{eq:supportcover} to the following $r$ support points: $z$ and $c_i-1$ copies of $e_i/c_i$ for each $i$. In coordinate $i$, their sum is
$z^{(i)}+(c_i-1)/c_i$. Thus $c_i z^{(i)}\ge1$ for some $i$.
Define the continuous function
\[
g:[0,1]^q\longrightarrow\mathbb R,\qquad
g(z):=\sum_{i=1}^q c_iZ^{(i)}(z)
     =\sum_{i=1}^q c_i z^{(i)}.
\]
Consequently, $g(z)\ge1$ for all $z\in S$. Moreover,
by linearity of the integral and \eqref{eq:int},
\[
\int_{[0,1]^q}g(z)\,d\sigma(z)
=\sum_{i=1}^q c_i
  \int_{[0,1]^q}Z^{(i)}(z)\,d\sigma(z)
\le\sum_{i=1}^q\frac{c_i}{L}=1.
\]
Thus $g=1$ on $S$: a support point with $g>1$ would, by
continuity, have a positive-measure neighbourhood on which $g$
exceeds one by a fixed amount. Combining $g(z)=1$ with
$c_i z^{(i)}\ge1$ and nonnegativity gives $z=e_i/c_i$. The support is therefore contained in the finite set
$\{e_1/c_1,\ldots,e_q/c_q\}$. Let
$p_i=\sigma(\{e_i/c_i\})$. Then $\sum_i p_i=1$, and the
$i$th coordinate integral is
\[
\int_{[0,1]^q}Z^{(i)}(z)\,d\sigma(z)
=\frac{p_i}{c_i}\le\frac1L
\]
by \eqref{eq:int}. Hence $p_i\le c_i/L$ for every $i$.
Since
\[
\sum_{i=1}^q p_i=1=\sum_{i=1}^q\frac{c_i}{L},
\]
the sum of these coordinatewise inequalities is an equality,
so each one is an equality:
\begin{equation}\label{eq:sigma}
\sigma=\sum_i\frac{c_i}{L}\delta_{e_i/c_i}.
\end{equation}
Finally, for each $h$ and $i\in[q]$, define
\[
I_{h,i}=\left\{v\in[t_h]:
\left\|z_{h,v}-\frac{e_i}{c_i}\right\|_\infty<\kappa\right\},
\qquad
I_{h,0}=[t_h]\setminus\bigcup_{i=1}^qI_{h,i}.
\]
These sets are determined by the $h$th vector family, whereas
the following neighbourhoods are fixed (independent of $h$):
\[
U_i=\left\{z\in[0,1]^q:\left\|z-\frac{e_i}{c_i}\right\|_\infty<\kappa\right\}
\qquad(i\in[q]).
\]
The centres of these open balls have pairwise $\ell_\infty$-distance at least $1/r>2\kappa$, so the sets $U_i$ are pairwise disjoint. By \eqref{eq:sigma}, the measure $\sigma$ is supported on their centres; in particular, $\sigma(\partial U_i)=0$ for every $i$. Part~\textup{(iv)} of Lemma~\ref{lem:portmanteau} now gives
\[
\frac{|I_{h,i}|}{t_h}=\sigma_h(U_i)\longrightarrow\sigma(U_i)=\frac{c_i}{L}
\qquad(i\in[q]).
\]
Since the $U_i$ are pairwise disjoint and their limiting masses sum to one, we also have
\[
\frac{|I_{h,0}|}{t_h}
=1-\sum_{i=1}^q\sigma_h(U_i)
\longrightarrow1-\sum_{i=1}^q\frac{c_i}{L}=0.
\]
For all sufficiently large $h$, these limits imply \eqref{eq:cluster}, contradicting the choice of the counterexamples.
\end{proof}

\section{Proof of stability}
In this section we use $k,m,D$ as in \eqref{eq:parameters}, so that $m=k+1$.
We first obtain covering weights from a regular partition. Lemma~\ref{lem:clustering} then identifies the parts, and an elementary repair puts their sizes within the exact capacities.
\subsection{Regularity and fractional matching lift}
For disjoint nonempty sets $X_1,\ldots,X_r$, let $d_H(X_1,\ldots,X_r)$ be the number of edges of $H$ meeting each set once, divided by $|X_1|\cdots|X_r|$. The tuple is $\eta$-regular in $H$ if
\[
|d_H(Y_1,\ldots,Y_r)-d_H(X_1,\ldots,X_r)|\le\eta
\]
whenever $Y_a\subseteq X_a$ and $|Y_a|\ge\eta|X_a|$ for all $a$. A partition is \emph{equitable} if its part sizes differ by at most one.

We use the following dense form of weak multicolor regularity. It is \cite[Lemma~3.1]{GGMS} with $p=1$, where the upper uniformity assumptions hold automatically with, for example, upper-density bound 2. If needed, increase the prescribed lower bound on the number of parts before applying that lemma.
\begin{lemma}[Weak regularity]\label{lem:regularity}
For every $\eta>0$ and integer $t_0\ge r$, there are integers $T,N$ such that any $r$-uniform hypergraphs $H_1,\ldots,H_q$ on a common vertex set of size $n\ge N$ admit an equitable partition $X_1,\ldots,X_t$, with $t_0\le t\le T$, such that, for every $i\in[q]$, at most $\eta\binom tr$ of the unordered $r$-tuples of distinct parts fail to be $\eta$-regular in $H_i$.
\end{lemma}
Call a tuple \emph{jointly regular} if it is regular in every color. At most $q\eta\binom tr$ tuples are not jointly regular. Fix $0<\eta<d<1/q$. Given an equitable partition of a coloring, define an $r$-graph $J_i$ on $[t]$ for each $i\in[q]$ by
\begin{equation}\label{eq:Ji}
Q\in E(J_i)\ \Longleftrightarrow\ \begin{cases}
Q\in\binom{[t]}r\text{ is jointly regular},\\
d_{H_i}((X_v)_{v\in Q})\ge d.
\end{cases}
\end{equation}
For each jointly regular $r$-set $Q$ of clusters, we retain $Q$ in every $J_i$ for which the density on $Q$ is at least $d$. Thus the reduced hypergraphs may overlap. This is important: an edge of density at least $d$ in color $i$ must be retained in $J_i$, even if it also belongs to another $J_j$. Since the color densities sum to one, every jointly regular tuple belongs to at least one $J_i$.

A fractional matching in an $r$-graph $J$ assigns nonnegative weights to its edges so that the sum at each vertex is at most one. A fractional vertex cover assigns nonnegative weights to its vertices so that the sum on every edge is at least one. Linear programming duality gives
\begin{equation}\label{eq:duality}
\begin{aligned}
\nu^*(J)&=\max\left\{\sum_{Q\in E(J)}x_Q:x_Q\ge0,\ \sum_{Q\ni v}x_Q\le1\text{ for all }v\right\}\\
&=\min\left\{\sum_{v\in V(J)}\omega(v):0\le\omega(v)\le1,\ \sum_{v\in Q}\omega(v)\ge1\text{ for all }Q\in E(J)\right\}.
\end{aligned}
\end{equation}
The upper bounds $\omega(v)\le1$ cause no loss: truncating a larger coordinate at one preserves every cover constraint.
\begin{lemma}[Fractional matching lift]\label{lem:lift}
Let $J_i$ be defined by \eqref{eq:Ji}, with $0<\eta<d<1/q$. Suppose the clusters have size $b$ or $b+1$, where $b$ is a positive integer. Then
\begin{equation}\label{eq:lift}
\nu(H_i)\ge(1-2\eta)b\nu^*(J_i)-\binom tr\qquad(i\in[q]).
\end{equation}
\end{lemma}
\begin{proof}
Take an optimal fractional matching $(x_Q)$ in $J_i$. For each $Q$, set a demand of $N_Q=\lfloor(1-2\eta)b x_Q\rfloor$ color-$i$ edges across its clusters. Process these demands in any order, choosing every edge disjoint from all edges already chosen. The total demand on a cluster $X_v$ is at most
\[
\sum_{Q\ni v}N_Q\le(1-2\eta)b\sum_{Q\ni v}x_Q\le(1-2\eta)b.
\]
At every stage each cluster has at least $2\eta b$ unused vertices. Since $b\ge1$ gives $2\eta b\ge\eta(b+1)$, each unused set is large enough for regularity. For the current tuple the color-$i$ density on its unused sets is at least $d-\eta>0$, so the next edge exists. The resulting matching has size
\[
\sum_QN_Q\ge(1-2\eta)b\sum_Qx_Q-|E(J_i)|\ge(1-2\eta)b\nu^*(J_i)-\binom tr.
\]
The total rounding loss is therefore at most the number of edges of the reduced hypergraph.
\end{proof}
\subsection{Repairing the part sizes}
\begin{lemma}[Partition repair]\label{lem:repair}
Let $c\in\Crq$ and $V=A_1\sqcup\cdots\sqcup A_q$. Suppose at most $B$ edges of $\chi$ violate $\chi(e)=i\Longrightarrow|e\cap A_i|\ge c_i$. Put
\[
E=\sum_i\max\{0,|A_i|-(c_i m-1)\}.
\]
Then
\begin{equation}\label{eq:repair}
\dist(\chi,\Erq)\le B+E\binom{n-1}{r-1}.
\end{equation}
\end{lemma}
\begin{proof}
Put
\[
F=\sum_i\max\{0,(c_i m-1)-|A_i|\}.
\]Then
\[
F-E=\sum_i(c_i m-1-|A_i|)=Lm-q-n=D\ge0.
\]

So the total unused capacity in underfull parts is $E+D\ge E$. Move exactly $E$ vertices from overfull parts to underfull parts without exceeding a receiving capacity. Edges avoiding the moved vertices retain their intersection profiles. Thus at most the original $B$ violations and the edges meeting a moved vertex need recoloring. Recolor every such edge whose original color is ineligible with any eligible color. Such a color exists by \eqref{eq:ci}, and the new partition respects the capacities. At most $E\binom{n-1}{r-1}$ edges meet a moved vertex, proving \eqref{eq:repair}.
\end{proof}
\subsection{Proof of the stability theorem}
\begin{proof}[Proof of Theorem~\ref{thm:stability}]
Fix $0<\varepsilon\le 1$. All constants below depend only on $r,q,\varepsilon$; in particular, they are chosen independently of $n$.

\smallskip
\noindent\emph{Step 1. Choice of parameters.}
Put $\alpha=\varepsilon/[4(4q+3)]$. Apply Lemma~\ref{lem:clustering} with this $\alpha$ to obtain $\delta>0$, which we may assume satisfies $\delta\le 1/L$. Choose
\[
0<d\le \min\left\{\frac{1}{2q},\frac{\varepsilon}{2^{r+3}q}\right\},
\]
and then choose $\eta,\mu>0$ sufficiently small that
\begin{equation}\label{eq:eta}
\eta<d,\qquad q\eta\le\frac{\delta}{2},\qquad
\frac{1+\mu}{L(1-2\eta)}<\frac1L+\frac\delta2.
\end{equation}
Next take an integer
\[
t_0\ge\max\left\{r,\frac8\varepsilon,\frac{2\binom r2}{\delta}\right\},
\]
and let $T,N$ be furnished by Lemma~\ref{lem:regularity}. Finally, choose $n_0\ge N$ sufficiently large that, whenever $n\ge n_0$,
\begin{equation}\label{eq:n0}
T\le\alpha n,\qquad q\le\alpha n,\qquad
\frac{(1+\mu)/L+T^r/n}{(1-2\eta)(1-T/n)}\le\frac1L+\delta.
\end{equation}
This is possible by \eqref{eq:eta}, since the fraction on the left converges to $(1+\mu)/[L(1-2\eta)]$ as $n\to\infty$.

\smallskip
\noindent\emph{Step 2. Recovering the threshold partition.}
Let $\chi$ satisfy the hypothesis of the theorem. Apply Lemma~\ref{lem:regularity} to the color classes $H_1,\ldots,H_q$ to obtain an equitable regular partition
\[
V=X_1\sqcup\cdots\sqcup X_t,\qquad t_0\le t\le T,
\]
whose cluster sizes are $b$ or $b+1$, where $b=\lfloor n/t\rfloor$. For each $k\in[q]$, form the reduced $r$-graph $J_k$ as in \eqref{eq:Ji}. We denote the vertex of $J_k$ corresponding to the cluster $X_j$ by $v_j$, so that $V(J_k)=\{v_1,\ldots,v_t\}$. Choose a minimum fractional vertex cover
\[
\omega_k:V(J_k)\to[0,1],\qquad v_j\mapsto\omega_k(v_j)\quad(j\in[t])
\]
of $J_k$. Here $\omega_k(v_j)$ denotes the fractional vertex-cover weight assigned to the vertex $v_j$ of $J_k$. By fractional matching--cover duality \eqref{eq:duality}, Lemma~\ref{lem:lift}, and the hypothesis on $\nu(H_k)$,
\begin{equation}\label{eq:37}
\begin{aligned}
\frac1t\sum_{j=1}^t\omega_k(v_j)
&=\frac{\nu^*(J_k)}t
\le \frac{(1+\mu)n/L+\binom tr}{(1-2\eta)bt}\\
&\le \frac{(1+\mu)/L+T^r/n}{(1-2\eta)(1-T/n)}
\le\frac1L+\delta,
\end{aligned}
\end{equation}
where we used $bt\ge n-t\ge n-T$ and $\binom tr\le T^r$.

Set $\mathbf z_j=(\omega_1(v_j),\omega_2(v_j),\ldots,\omega_q(v_j))$ for each $j\in[t]$. Thus $\mathbf z_1,\ldots,\mathbf z_t$ are the $t$ vectors to which Lemma~\ref{lem:clustering} will be applied. Choose indices $j_1,\ldots,j_r$ independently and uniformly from $[t]$, with replacement. The probability that two indices coincide is at most $\binom r2/t$. Conditional on the indices being distinct, their underlying $r$-set is uniform in $\binom{[t]}r$, and it fails to be jointly regular with probability at most $q\eta$. Every jointly regular $r$-set belongs to at least one $J_k$, because the color densities sum to one and $d<1/q$. For that $k$, the fractional cover constraint gives $\sum_{a=1}^r\omega_k(v_{j_a})\ge1$. Consequently,
\[
\mathbb P\left(\max_{k\in[q]}\sum_{a=1}^r\omega_k(v_{j_a})<1\right)
\le q\eta+\frac{\binom r2}{t}
\le q\eta+\frac{\binom r2}{t_0}\le\delta.
\]
Together with \eqref{eq:37}, this verifies the hypotheses of Lemma~\ref{lem:clustering}. Hence there exist $c=(c_1,\ldots,c_q)\in\Crq$ and a partition $[t]=I_0\sqcup I_1\sqcup\cdots\sqcup I_q$ satisfying \eqref{eq:cluster}.

Let
\[
A_i^0=\bigcup_{v\in I_i}X_v,\qquad Z=\bigcup_{v\in I_0}X_v.
\]
Since the partition is equitable, Lemma~\ref{lem:clustering} yields
\[
|Z|\le\alpha t(b+1)\le2\alpha n,
\qquad
\left||A_i^0|-\frac{c_i n}{L}\right|\le\alpha n+t\le2\alpha n.
\]
Distribute the vertices of $Z$ arbitrarily among the $A_i^0$, obtaining a partition $V=A_1\sqcup\cdots\sqcup A_q$. It follows that
\begin{equation}\label{eq:38}
\left||A_i|-\frac{c_i n}{L}\right|\le4\alpha n
\qquad(i\in[q]).
\end{equation}

\smallskip
\noindent\emph{Step 3. Controlling threshold violations and repairing the partition.}
We first establish a useful implication. Suppose that an edge $e\in\binom Vr$ of color $i=\chi(e)$ has the following properties:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=0pt]
\item $e\cap Z=\varnothing$;
\item $|e\cap X_v|\le1$ for every $v\in[t]$;
\item the set $Q=\{v\in[t]:e\cap X_v\ne\varnothing\}$ is jointly regular;
\item $d_{H_i}((X_v)_{v\in Q})\ge d$.
\end{enumerate}
We claim that $e$ satisfies the color-$i$ threshold, namely
\[
|e\cap A_i|\ge c_i.
\]
Indeed, conditions (i)--(ii) imply $Q\in\binom{[t]}r$ and $Q\subseteq I_1\cup\cdots\cup I_q$. Write $a_i=|Q\cap I_i|$. Since $e$ uses exactly one vertex of each cluster indexed by $Q$, and $Z$ contains all clusters indexed by $I_0$, we have $|e\cap A_i|=a_i$. On the other hand, (iii)--(iv) and \eqref{eq:Ji} imply $Q\in E(J_i)$. The fractional vertex cover therefore satisfies
\[
1\le\sum_{j\in Q}\omega_i(v_j).
\]
By the definition of the sets $I_j$ in Lemma~\ref{lem:clustering}, with $\kappa=1/(4r^2)$,
\[
\sum_{j\in Q}\omega_i(v_j)
\le \frac{a_i}{c_i}+r\kappa.
\]
If $a_i<c_i$, then $a_i\le c_i-1$, and since $c_i\le r$ we obtain
\[
1\le\sum_{j\in Q}\omega_i(v_j)
\le1-\frac1{c_i}+\frac1{4r}
\le1-\frac1r+\frac1{4r}<1,
\]
a contradiction. Hence $a_i\ge c_i$, proving the claim.

Let $B$ be the number of edges violating $\chi(e)=i\Rightarrow|e\cap A_i|\ge c_i$. By the claim, every such edge fails at least one of (i)--(iv). We may therefore bound $B$ by counting, respectively, edges meeting $Z$, edges using some cluster more than once, edges spanning a non-jointly-regular $r$-tuple of distinct clusters, and color-$i$ edges of density below $d$ in jointly regular tuples. The last class contributes at most a proportion $qd$ in each jointly regular tuple, since there are at most $q$ possible colors. Using the bound $q\eta\binom tr$ on non-jointly-regular tuples, we obtain
\begin{equation}\label{eq:39}
\begin{aligned}
B\le{}& |Z|\binom{n-1}{r-1}
+\sum_{v=1}^t\binom{|X_v|}{2}\binom{n-2}{r-2}\\
&+q(\eta+d)\binom tr(b+1)^r.
\end{aligned}
\end{equation}
Here we deliberately overcount: the first three classes may include edges that already satisfy their color thresholds.

Since $b+1\le2n/t$ and
\[
\sum_{v=1}^t\binom{|X_v|}{2}\le\frac{t(b+1)^2}{2}\le\frac{2n^2}{t},
\]
we infer from \eqref{eq:39}, $|Z|\le2\alpha n$, and $t\ge t_0$ that
\begin{equation}\label{eq:310}
\frac{B}{n^r}\le2\alpha+\frac2{t_0}+2^rq(\eta+d).
\end{equation}

It remains to enforce the exact part capacities. Put $u_i=c_i m-1$. Since $m=(n+q+D)/L\ge n/L$, we have $u_i\ge c_i n/L-1$. Thus \eqref{eq:38} gives
\[
E:=\sum_{i=1}^q\max\{0,|A_i|-u_i\}
\le q(4\alpha n+1)\le(4q+1)\alpha n.
\]
Applying Lemma~\ref{lem:repair} and \eqref{eq:310}, we conclude that
\[
\frac{\dist(\chi,\Erq)}{n^r}
\le\frac{B}{n^r}+\frac En
\le(4q+3)\alpha+\frac2{t_0}+2^rq(\eta+d)
\le\frac{3\varepsilon}{4}<\varepsilon,
\]
where each of the three terms is at most $\varepsilon/4$ by our choice of parameters. This proves the theorem.
\end{proof}

\section{From stability to the exact normal form}
In this section $m$ is the prescribed common target in Theorem~\ref{thm:A}. The threshold family $\Erq$ still uses the parameter $k+1$ determined by $n$ in \eqref{eq:parameters}.
\subsection{Sufficiency and bounded witnesses}
\begin{proof}[Proof of the sufficiency in Theorem~\ref{thm:A}]
Suppose \eqref{eq:exactparts}--\eqref{eq:budget} hold. If $N$ were a color-$i$ matching with $m$ edges, then
\[
|W_i|\ge\sum_{e\in N}|e\cap W_i|
\ge c_i m-\sum_{e\in N\cap F_i}\delta_i(e)
\ge c_i m-s_i=|W_i|+1,
\]
a contradiction. Thus $\nu(H_i)<m$ for every $i$.

If a matching in $H_i$ violates \eqref{eq:budget}, discard all edges outside $F_i$ and take violating edges in any order until their total deficit first exceeds $s_i$. Each contributes at least one, so at most $s_i+1$ edges suffice.
\end{proof}
\subsection{A profile switching lemma}
Let $a=(a_1,\ldots,a_q)$ be a nonnegative integer vector of sum $r$, and let $h$ be a positive integer. For disjoint sets $U_j$ of sizes $a_j h$, write
\[
K(a;U_1,\ldots,U_q)=\left\{e\subseteq\bigcup_jU_j:|e\cap U_j|=a_j\text{ for all }j\right\}.
\]
For an edge family $B$, let $d_B(v)=|\{e\in B:v\in e\}|$ and $\Delta(B)=\max_v d_B(v)$. The following form of the switching argument of \cite{LTWY} gives an explicit sufficient bound on the maximum degree of a forbidden edge family. In the proof, we call the edges of $B$ bad and the other edges good.
\begin{lemma}[Profile switching]\label{lem:switching}
Allow $U_j=\varnothing$ when $a_j=0$. If $h\ge r$ and $B\subseteq K(a;U_1,\ldots,U_q)$ satisfies
\begin{equation}\label{eq:switch}
r\Delta(B)<(h-1)_{r-1}:=(h-1)(h-2)\cdots(h-r+1),
\end{equation}
then $K(a;U_1,\ldots,U_q)\setminus B$ contains a perfect matching of size $h$. In particular, $\Delta(B)=o(h^{r-1})$ suffices as $h\to\infty$.
\end{lemma}
\begin{proof}
For each $j$, write $U_j$ as the disjoint union of $h$ labelled blocks of size $a_j$ (all empty if $a_j=0$). Unite blocks with the same label. This gives a perfect matching in the complete profile hypergraph. Choose one, $M$, with as few bad edges as possible, and suppose $e_0\in M\cap B$.

Divide the positions $0,\ldots,r-1$ into groups of sizes $a_1,\ldots,a_q$. Label the vertices of every edge of $M$ by these positions, so that the same positions always belong to the same part $U_j$. Fix all labels before making the following choices.

Choose ordered distinct edges $e_1,\ldots,e_{r-1}\in M\setminus\{e_0\}$. For $0\le a,b<r$, let $x_{a,b}$ be the vertex in position $b$ of $e_a$. Put
\[
f_s=\{x_{a,b}:a+b\equiv s\pmod r\},\qquad 0\le s<r.
\]
Each new edge has one vertex from each position, hence the correct profile. The new edges are disjoint, cover the same vertices as the selected old edges, and $f_s$ contains the fixed vertex $x_{0,s}$.

For a fixed $s$, any prescribed edge arising as $f_s$ determines at most one ordered tuple $(e_1,\ldots,e_{r-1})$ of old edges. Each of its vertices identifies its old matching edge and its fixed position $b$, and hence that edge's row $a\equiv s-b\pmod r$. At most $d_B(x_{0,s})$ choices therefore make $f_s$ bad. At most $r\Delta(B)$ choices make any new edge bad, whereas there are $(h-1)_{r-1}$ choices in total. By \eqref{eq:switch}, one choice has all new edges good. Switching to these edges reduces the number of bad edges, a contradiction.
\end{proof}
\subsection{One inequality for capacities and deficits}
For a matching $M$, write $V(M)=\bigcup_{e\in M}e$, with $V(\varnothing)=\varnothing$. The next lemma refines the exceptional-vertex completion in \cite{LTWY} by allowing a matching of sublinear size to be prescribed first. In fact, we prove the following extension property. Under the hypotheses up to and including \eqref{eq:baseline}, for all sufficiently large members of the sequence, every color-$i$ matching $M$ with $|M|\le B$ that violates \eqref{eq:capacity} extends to a color-$i$ matching of size $m$.
\begin{lemma}[Completion of a prescribed matching]\label{lem:completion}
Fix $c\in\Crq$, $i\in[q]$, and $\gamma>0$. Consider a sequence of $q$-colorings of complete $r$-graphs, with an integer parameter $m\to\infty$, a nonnegative integer bound $B=B(m)=o(m)$ and vertex partitions
\[
V=A_1\sqcup\cdots\sqcup A_q\sqcup X,\qquad |A_j|=c_jm+o(m),\qquad |X|=o(m).
\]
Let $p^{(i)}=c-\one+e_i$. Suppose the family of edges in the cores $A_1,\ldots,A_q$ with profile $p^{(i)}$ that are not colored $i$ has maximum degree $o(m^{r-1})$. Let $Y\subseteq X$ and put $W=A_i\sqcup Y$. Assume each $x\in Y$ belongs to at least $\gamma m^{r-1}$ color-$i$ edges $\{x\}\cup S$ with
\begin{equation}\label{eq:baseline}
S\subseteq A_1\cup\cdots\cup A_q,\qquad |S\cap A_j|=c_j-1\qquad(j\in[q]).
\end{equation}
Suppose $\nu(H_i)<m$ for every member of the sequence. Then, for all sufficiently large members of the sequence, every color-$i$ matching $M$ with $|M|\le B$, including the empty matching, satisfies
\begin{equation}\label{eq:capacity}
c_i|M|-|V(M)\cap W|\le c_im-|W|-1.
\end{equation}
The left side of \eqref{eq:capacity} may be negative for a general matching. It equals the sum of the positive deficits when every edge of $M$ is violating relative to $W$.
\end{lemma}
\begin{proof}
Fix a member of the sequence and a color-$i$ matching $M$ with $|M|\le B$. Set
\[
\ell=|M|,\qquad a_j=|V(M)\cap A_j|,\qquad b=|V(M)\cap Y|,\qquad t=|Y|-b.
\]
Then $\ell\le B$, $a_j\le rB=o(m)$ and $t=o(m)$. We work with a sufficiently large member of the sequence; the estimates below will be uniform over all such $M$. If \eqref{eq:capacity} fails, integrality gives
\begin{equation}\label{eq:failcapacity}
c_i\ell-a_i-b\ge c_im-|W|.
\end{equation}
For each $x\in Y\setminus V(M)$, choose a color-$i$ edge $\{x\}\cup S_x$ satisfying \eqref{eq:baseline}, disjoint from $M$ and the previously chosen edges. This is possible greedily. At most $rB+(r-1)|Y|=o(m)$ core vertices are forbidden. Each forbidden core vertex excludes at most $\binom{|V|-2}{r-2}=O_{r,q}(m^{r-2})$ candidates through $x$, since $|V|=Lm+o(m)$. Thus at most $o(m^{r-1})$ of the at least $\gamma m^{r-1}$ color-$i$ candidates are excluded. The noncore vertex of each edge is its own distinct $x$, outside $V(M)$.

After these $t$ choices, we seek $h=m-\ell-t=(1-o(1))m$ further color-$i$ edges of profile $p^{(i)}$. In the $i$th core, the number of remaining vertices minus the number required is
\begin{equation}\label{eq:corei}
\begin{aligned}
|A_i|-a_i-t(c_i-1)-c_ih
&=c_i\ell-a_i+t+|A_i|-c_im\\
&=c_i\ell-a_i-b+|W|-c_im\ge0,
\end{aligned}
\end{equation}
by \eqref{eq:failcapacity}. For $j\ne i$, the difference is
\begin{equation}\label{eq:corej}
\begin{aligned}
|A_j|-a_j-t(c_j-1)-(c_j-1)h
&=|A_j|-(c_j-1)m-a_j+(c_j-1)\ell\\
&=m+o(m)>0.
\end{aligned}
\end{equation}
For sufficiently large $m$, we have $h\ge r$. Choose subsets of the remaining cores having exactly $p_j^{(i)}h$ vertices in each $A_j$. The wrong-color family on them still has maximum degree $o(m^{r-1})=o(h^{r-1})$. Lemma~\ref{lem:switching} supplies $h$ disjoint color-$i$ edges. Together with $M$ and the $t$ selected links, they form a matching of size $\ell+t+h=m$, a contradiction. The number of forbidden core vertices is bounded by $rB+(r-1)|Y|$, independently of the choice of $M$. The switching bound also depends only on the given wrong-color maximum degree and on $h=m-O(B)-o(m)$. Consequently, one sufficiently large index works simultaneously for all matchings with $|M|\le B$.
\end{proof}
\subsection{Necessity of the normal form}
\begin{proof}[Proof of the necessity in Theorem~\ref{thm:A}]
Suppose no pair $\eta_0,m_0$ works. For every positive integer $j$, choose a counterexample with $m=m_j\ge j$ and $0\le d=d_j\le m_j/j$. Along this sequence $d=o(m)$ and $n=Lm-q-d\sim Lm$. This reduction allows us to use Lemma~\ref{lem:completion} with a sublinear bound despite the linear range in the statement.

\emph{Step 1. Remove vertices with large error degree.} Since every color avoids a matching of size $m$,
\[
 \max_i\nu(H_i)\le m-1=\frac nL+\frac{q+d}{L}-1=\frac nL+o(n).
\]
The sequential form of Theorem~\ref{thm:stability} yields $\psi\in\Erq$ with
\[
\mathcal B=\{e:\chi(e)\ne\psi(e)\},\qquad |\mathcal B|=o(n^r)=o(m^r).
\]
Let $A'_1,\ldots,A'_q$ be a witnessing partition for $\psi$. After passing to a subsequence, its vector $c\in\Crq$ is fixed, because there are finitely many such vectors. By \eqref{eq:partsize}, $|A'_j|=c_jn/L+O_{r,q}(1)=c_jm+o(m)$.

Write $\beta=|\mathcal B|/m^r=o(1)$, put $\theta=\sqrt\beta+m^{-1/2}$, and let
\[
X=\{v:d_{\mathcal B}(v)>\theta m^{r-1}\},\qquad A_j=A'_j\setminus X.
\]
Since $\sum_vd_{\mathcal B}(v)=r|\mathcal B|$,
\[
|X|\le\frac{r\beta}{\theta}m=o(m),\qquad |A_j|=c_jm+o(m).
\]
An edge in the cores with profile $p^{(i)}=c-\one+e_i$ has only color $i$ eligible in $\psi$. Every such edge not colored $i$ in $\chi$ therefore belongs to $\mathcal B$. Its wrong-color family has maximum degree at most $\theta m^{r-1}=o(m^{r-1})$.

\emph{Step 2. Assign the exceptional vertices to colors.} For $x\in X$, the number of edges $\{x\}\cup S$ with $|S\cap A_j|=c_j-1$ for every $j$ is
\[
\prod_{j=1}^q\binom{|A_j|}{c_j-1}=\Theta_{r,q}(m^{r-1}).
\]
Here $|A_j|=c_jm+o(m)$ and $\sum_j(c_j-1)=r-1$. By the pigeonhole principle, one color $\tau(x)$ occurs on at least $\gamma m^{r-1}$ of these edges, for a fixed $\gamma>0$ depending only on $r,q$. Indeed, the leading coefficient of the product above is $\prod_j c_j^{c_j-1}/(c_j-1)!>0$, with $0!=1$; there are only finitely many possible vectors $c$. Fix such a color for each $x$ and put
\[
X_i=\{x\in X:\tau(x)=i\},\qquad W_i=A_i\sqcup X_i.
\]
These sets form a partition of $V$.

\emph{Step 3. Recover the capacities and deficit budgets.} Apply Lemma~\ref{lem:completion} with $B=d+1=o(m)$, $Y=X_i$ and $W=W_i$, for each $i$. Its hypotheses follow from Steps 1--2 and $\nu(H_i)\le m-1$. Since there are only $q$ colors, the conclusions hold simultaneously for all $i$ from some index onwards. Hence every color-$i$ matching with at most $d+1$ edges obeys
\begin{equation}\label{eq:47}
c_i|M|-|V(M)\cap W_i|\le c_im-|W_i|-1.
\end{equation}
Taking $M=\varnothing$ defines nonnegative integers
\[
s_i=c_im-|W_i|-1\ge0.
\]
Because the $W_i$ partition $V$,
\begin{equation}\label{eq:48}
|W_i|=c_im-1-s_i,\qquad\sum_i s_i=Lm-n-q=d.
\end{equation}
For a matching $M$ of violating color-$i$ edges, disjointness gives
\[
\sum_{e\in M}\delta_i(e)=c_i|M|-|V(M)\cap W_i|.
\]
If it violated the budget $s_i$, the bounded-witness argument at the start of this section would give a violating submatching with at most $s_i+1\le d+1$ edges. This contradicts \eqref{eq:47}.

Thus \eqref{eq:exactparts}--\eqref{eq:budget} hold for every sufficiently large member of the counterexample sequence. This contradiction proves the necessity of the normal form for some $\eta_0>0$ and $m_0$ depending only on $r,q$.
\end{proof}
\section{Consequences and examples}\label{sec:examples}
We now specialize to $m=k+1$ and $d=D$ throughout this section. The normal form used below is that of Corollary~\ref{cor:exact}.
\subsection{Zero slack, unit slack and a bounded exceptional set}
\begin{corollary}[Zero and unit slack]\label{cor:slack}
For fixed $r,q$ and all sufficiently large $n$, the following hold.
\begin{enumerate}[label=(\roman*)]
\item If $D=0$, equivalently $n=Lk+r-1$, every extremal coloring belongs to $\Erq$, with $|W_i|=c_i m-1$ for every $i$.
\item If $D=1$, every extremal coloring has a normal form with a distinguished color $i_0$ such that $s_{i_0}=1$ and all other budgets are zero. All violating edges have color $i_0$, meet $W_{i_0}$ in exactly $c_{i_0}-1$ vertices, and form an intersecting family, possibly empty.
\end{enumerate}
Conversely, the respective descriptions give extremal colorings whenever the stated partition exists.
\end{corollary}
\begin{proof}
When $D=0$, all budgets are zero, so even a single violating edge is forbidden. When $D=1$, exactly one budget equals one. The one-edge tests force the violating edges of that color to have deficit one, and the two-edge tests forbid disjoint pairs of such edges. Conversely, under either description, every matching contains at most $s_i$ violating edges of color $i$, each of deficit one. The sufficiency part of Corollary~\ref{cor:exact} gives extremality.
\end{proof}
\begin{corollary}[Exceptional vertices]\label{cor:exceptional}
For fixed $r,q$ and all sufficiently large $n$, every extremal coloring has a normal-form partition and a set $Z$ with $|Z|\le rD$ meeting every violating edge. In particular,
\begin{equation}\label{eq:51}
\dist(\chi,\Erq)\le rD\binom{n-1}{r-1}=O_{r,q}(n^{r-1}).
\end{equation}
\end{corollary}
\begin{proof}
Every violating edge has deficit at least one, so the budget condition gives $\nu(F_i)\le s_i$. The vertices of any inclusion-maximal matching $M_i$ in $F_i$ meet every edge of that family; otherwise a disjoint edge could be added. Thus $Z=\bigcup_iV(M_i)$ meets all violating edges and $|Z|\le r\sum_i s_i=rD$. Recolor each violating edge with any eligible color. The part capacities are already respected, so the result belongs to $\Erq$. At most $|Z|\binom{n-1}{r-1}$ edges are changed.
\end{proof}
After deleting $Z$, the induced coloring obeys the original threshold rule on the inherited parts. This need not make it extremal at the smaller order, where the floor parameter is recomputed.
\subsection{Constructing the normal forms}
The normal form gives a construction of every extremal coloring of sufficiently large order. Choose $c,s$ and a partition satisfying \eqref{eq:exactparts} with $d=D$. For each $i$, choose a family
\[
F_i\subseteq\{e\in\tbinom Vr:|e\cap W_i|<c_i\}
\]
satisfying \eqref{eq:budget}, with the families pairwise disjoint as sets of edges. Assign color $i$ to every edge in $F_i$, and assign any eligible color to each remaining edge. Eligibility is always possible by \eqref{eq:ci}. Sufficiency and necessity show that this generates exactly all extremal colorings of sufficiently large order.

Up to permutation of colors, the threshold types correspond to partitions of $r-1$ into at most $q$ parts, since $\sum_i(c_i-1)=r-1$. For $r=3$ the two types are
\[
(3,1,\ldots,1)\qquad\text{and}\qquad(2,2,1,\ldots,1).
\]
For $r=3$, $q=2$, their respective part sizes are
\[
(3k+2-s_1,\ k-s_2)\qquad\text{and}\qquad(2k+1-s_1,\ 2k+1-s_2),\qquad s_1+s_2=D.
\]
For all sufficiently large $k$, the four orders with the same extremal matching number $k$ are described by
\[
\begin{array}{ccl}
n&D&\text{condition in the normal form}\\\hline
4k+2&0&\text{no violating edges}\\
4k+1&1&\text{an intersecting family of deficit-one edges}\\
4k&2&\text{total budget two; tests on at most three edges}\\
4k-1&3&\text{total budget three; tests on at most four edges.}
\end{array}
\]
The intersecting family in the second row may be empty.
\subsection{Nonzero budgets cannot be removed}
\begin{proposition}\label{prop:budget}
For all $r,q\ge2$ and $k\ge2$, there is an extremal coloring on $n=Lk+r-2$ vertices, so $D=1$, that does not belong to $\Erq$.
\end{proposition}
\begin{proof}
Partition $V=A\sqcup B_2\sqcup\cdots\sqcup B_q$, where $|A|=rk+r-2$ and $|B_i|=k$. Color all $r$-sets in $A$ with color 1, and every other edge with any color $i\ge2$ whose part $B_i$ it meets. Fix $b\in B_2$ and a nonempty proper family $\mathcal G\subsetneq\binom A{r-1}$. Recolor $\{b\}\cup S$ with color 1 for every $S\in\mathcal G$.

Every edge of color $i\ge2$ still meets $B_i$, so its matching number is at most $k$. A color-1 matching uses at most one recolored edge, since those edges all contain $b$. A matching of $k+1$ color-1 edges would thus require at least $r(k+1)-1=rk+r-1>|A|$ vertices of $A$. The complete color-1 hypergraph on $A$ contains $k$ disjoint edges, so the coloring is extremal.

Suppose it had a threshold representation with parts $W_i$ and vector $c$. Since every $r$-subset of $A$ has color 1, at most $r-c_1$ vertices of $A$ can lie outside $W_1$; otherwise some $r$-subset of $A$ would meet $W_1$ fewer than $c_1$ times. Hence
\[
rk+c_1-2=|A|-(r-c_1)\le|A\cap W_1|\le|W_1|\le c_1(k+1)-1.
\]
Thus $(r-c_1)k\le1$, and $k\ge2$ forces $c_1=r$. Consequently $A\subseteq W_1$. A recolored edge exists and forces $b\in W_1$ too. Choose $S'\in\binom A{r-1}\setminus\mathcal G$. The edge $\{b\}\cup S'$ meets only $B_2$ among the $B_i$ and was not recolored, so has color 2. But it is wholly in $W_1$, contradicting the positive threshold for color 2.
\end{proof}
The displayed construction has a normal form with $c=(r,1,\ldots,1)$, $W_1=A$, $W_i=B_i$ for $i\ge2$, $s_1=1$ and all other budgets zero. Its violating edges all contain $b$ and have deficit one. Choosing $\mathcal G$ of size $\Theta(n^{r-1})$ shows why a bounded deficit budget does not bound the number of violating edges by a constant.
\subsection{A small-order exception}
\begin{proposition}\label{prop:small}
There is an extremal two-coloring of $K_6^{(3)}$ with $D=0$ that has no threshold representation.
\end{proposition}
\begin{proof}
Partition $V=A\sqcup B$ with $|A|=|B|=3$, and color a triple red if $|e\cap A|$ is even and blue if it is odd. Two disjoint triples are complementary, so their intersection sizes with $A$ sum to three and have opposite parity. Both colors occur and neither contains two disjoint edges; thus the coloring is extremal with $k=\lfloor7/4\rfloor=1$ and $D=4(1+1)-2-6=0$.

Its red degree multiset is $(6,6,6,4,4,4)$: a vertex of $A$ lies in $2\cdot3=6$ red triples, and a vertex of $B$ lies in $1+\binom32=4$. A threshold representation with red as the first color has vector $(2,2)$, $(3,1)$ or $(1,3)$. The corresponding red degree multisets are
\[
(7,7,7,3,3,3),\qquad(6,6,6,6,6,0),\qquad(10,4,4,4,4,4).
\]
These are respectively the majority rule on parts of size three, a complete 3-graph on five vertices, and the family of all triples containing a fixed vertex. None agrees with the degrees above.
\end{proof}
The sufficiently-large-order hypothesis is therefore necessary in general. The proof gives no explicit dependence of the clustering or stability parameters, and no explicit value of $n_{\mathrm{ex}}(r,q)$. Classifying all smaller orders and obtaining bounds uniform in growing $r$ or $q$ are not addressed here.

\section{Unequal matching targets}\label{sec:unequal}
Throughout Sections~\ref{sec:unequal} and~\ref{sec:gap}, $m=\max_i t_i$. We first recall the proof of \eqref{asymR}, since the coloring of the new edges will also be used in the proof of Theorem~\ref{thm:B}.
\subsection{The Ramsey number for unequal targets}
Choose $a$ with $t_a=m$. On $(r-1)m+\sum_i(t_i-1)$ vertices take a partition with $rm-1$ vertices in part $a$ and $t_i-1$ in each other part $i$. Color the edges inside part $a$ with $a$. Give every other edge a color $i\ne a$ whose part it meets. A matching of color $a$ has size at most $\lfloor(rm-1)/r\rfloor=m-1$. For $i\ne a$ each edge of color $i$ uses a vertex of its own part, so $\nu_i\le t_i-1$. This proves the lower bound.

For the reverse inequality suppose that a coloring on one more vertex avoids all targets. Add disjoint sets $U_i$ of $m-t_i$ new vertices each. Retain all old colors and give each new edge any color $i$ for which it meets $U_i$. The new order is
\[
 (r-1)m+\sum_i(t_i-1)+1+\sum_i(m-t_i)=Lm-q+1.
\]
A matching of color $i$ has at most $t_i-1$ old edges and at most $|U_i|$ new edges, hence at most $m-1$ edges. This contradicts the Alon--Frankl--Lov\'asz theorem, which guarantees a monochromatic matching of size $\lfloor((Lm-q+1)+q-1)/L\rfloor=m$.

\subsection{The exact description for unequal targets}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
A matching of size $t_i$ in $H_i$ would require at least $c_it_i-s_i>|W_i|$ vertices of $W_i$. This proves sufficiency. The test bound follows from the positive integer deficits.

For necessity, take $\eta=\min\{\eta_0,1/(8r)\}$ and increase $m_0$ if necessary. Put $a_i=m-t_i$. Adjoin pairwise disjoint sets $U_i$ of $a_i$ new vertices to $V$, obtaining $\widehat V$. Keep the coloring on $\binom Vr$. For every new $r$-set $e$, choose one color $i$ with $e\cap U_i\ne\varnothing$. In particular an edge containing just one new vertex $x\in U_i$ must receive color $i$. A color-$i$ matching contains at most $a_i$ new edges, so its size is at most $t_i-1+a_i=m-1$. By \eqref{asymR},
\[
 |\widehat V|=R(\bt)-1-d+\sum_i(m-t_i)=Lm-q-d.
\]
Apply Theorem~\ref{thm:A} to the enlarged coloring to obtain parts $P_i$, thresholds $c_i$ and budgets $\sigma_i$ with $\sum_i\sigma_i=d$. Put $W_i=P_i\cap V$.

\smallskip\noindent\emph{Room for disjoint extensions.}
We claim that, whenever $a_i>0$,
\begin{equation}\label{outside}
 |V\setminus W_i|\ge m-1-2d.
\end{equation}
For $c_i<r$ this follows from $|V|\ge rm-1-d$ and $|P_i|\le(r-1)m-1$. Suppose $c_i=r$. Then $|U_i\setminus P_i|\le\sigma_i$. Otherwise, choose $\sigma_i+1$ such vertices and complete each to an edge using disjoint $(r-1)$-sets from $V$. There are enough vertices since $|V|\ge rm-1-d\ge(r-1)(d+1)$. These edges have color $i$ and each misses the threshold $r$, contradicting \eqref{eq:budget}. Hence $|U_i\cap P_i|\ge a_i-\sigma_i$. As $t_i<m$, some other target equals $m$, and \eqref{asymR} gives $|V|\ge rm-1+(t_i-1)-d$. Consequently
\[
 |V\setminus W_i|\ge |V|-(rm-1)+a_i-\sigma_i
 \ge m-1-d-\sigma_i\ge m-1-2d .
\]

\smallskip\noindent\emph{Recovering the budgets.}
Fix a matching $K$ of at most $d+1$ original color-$i$ edges. We claim
\begin{equation}\label{charge}
 \operatorname{def}_i(K;W_i)+c_ia_i-|U_i\cap P_i|\le\sigma_i .
\end{equation}
If $a_i=0$, this follows from \eqref{eq:budget}. Otherwise the contribution from the auxiliary vertices is
\[
 \sum_{x\in U_i}\bigl(c_i-\mathbf 1_{\{x\in P_i\}}\bigr).
\]
All terms are nonnegative integers. If \eqref{charge} failed, at most $\sigma_i+1\le d+1$ positive terms from the two sums would already exceed $\sigma_i$. Retain the chosen old edges. For each chosen $x\in U_i$, form an edge with $r-1$ fresh vertices of $V\setminus W_i$, avoiding $V(K)$ and all previous choices. Indeed, by \eqref{outside} and $d\le m/(8r)$, for all sufficiently large $m$,
\[
 |V\setminus W_i|\ge m-1-2d\ge r(d+1)+(r-1)(d+1).
\]
Each new edge has color $i$ and meets $P_i$ only in $x$ if $x\in P_i$, and otherwise misses $P_i$. Its deficit is exactly the chosen summand. The resulting matching contradicts \eqref{eq:budget}, proving \eqref{charge}.

Since $U_i\cap P_i\subseteq P_i\setminus V$, we obtain
\[
\begin{aligned}
 s_i:=c_it_i-1-|W_i|
 &=\sigma_i-c_ia_i+|P_i\setminus V|\\
 &\ge\sigma_i-c_ia_i+|U_i\cap P_i|
 \ge\operatorname{def}_i(K;W_i).
\end{aligned}
\]
In particular $s_i\ge0$ by the empty matching. Using $\sum_i(c_i-1)=r-1$ gives
\[
 \sum_i s_i=\sum_i(c_it_i-1)-|V|
 =d-\sum_i(c_i-1)(m-t_i).
\]
Now $s_i\le d$, so testing matchings of size at most $d+1$ suffices for \eqref{asymdef}.
\end{proof}

\begin{corollary}[Critical colorings]\label{cor:crit}
At $n=R(\bt)-1$, for sufficiently large $m$, a coloring avoids all targets if and only if it has a threshold partition $(T_i)$ with $|T_i|=c_it_i-1$ and $c_i=1$ whenever $t_i<m$. In particular, for every $j$ with $t_j<m$,
\begin{equation}\label{cover}
 |T_j|=t_j-1,\qquad \psi(e)=j\ \Longrightarrow\ e\cap T_j\ne\varnothing,
\end{equation}
where $\psi$ denotes the coloring. If only one color attains $m$, its threshold is $r$ and its part has size $rm-1$.
\end{corollary}
\begin{proof}
In \eqref{struct} take $d=0$. Every summand is nonnegative, so all $s_i$ vanish and $(c_i-1)(m-t_i)=0$ for every $i$. A single violating edge would contradict \eqref{asymdef}. Conversely, these conditions give \eqref{struct} and \eqref{asymdef} with $d=0$. The last assertion follows from $\sum_i(c_i-1)=r-1$.
\end{proof}

\section{A sharp transition in asymmetric stability}\label{sec:gap}
We work at $n=R(\bt)-1$ and retain the notation of Theorem~\ref{thm:D}. The following example illustrates why even a unit increase can require a positive proportion of all edges to change color.
\stage{Consecutive targets}
For $q=2$ and $\bt=(m,m-1)$, split the $(r+1)m-3$ vertices into $A,B$ of sizes $m-1,rm-2$. Color edges meeting $A$ red and edges inside $B$ blue. Then $\nu_{\rm red}\le m-1$ and $\nu_{\rm blue}=\lfloor(rm-2)/r\rfloor=m-1$, so $u=1$ suffices. In any critical coloring, \eqref{cover} gives a set $T$ of size $m-2$ meeting all blue edges. Thus all edges inside $B\setminus T$ must change, at least $\binom{(r-1)m}{r}$ in total.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Fix $0<\rho\le\min\{\eta/(2L),1/(4L)\}$ depending only on $r,q$. First let $1\le u\le\rho m$. Set $x_i=t_i+u$ for $i\in[q]$, $\bx=(x_1,\ldots,x_q)$ and $M=m+u$. Then
\[
 d=R(\bx)-1-n=(r-1)u+qu=Lu\le\eta m/2\le\eta M.
\]
Thus for any admissible $\chi$, Theorem~\ref{thm:B} applied to $\bx$ gives a partition $(W_i)$ and thresholds $c$ with
\begin{equation}\label{budget}
 |W_i|=c_i(t_i+u)-1-s_i,\qquad
 \sum_i s_i+\sum_i(c_i-1)(m-t_i)=Lu.
\end{equation}

\stage{Upper bound when $g>Lu$}
If $t_i<m$ and $c_i\ge2$, then $(c_i-1)(m-t_i)\ge g>Lu$, contradicting \eqref{budget}. Consequently $c_i>1$ implies $t_i=m$ and $\sum_i s_i=Lu$. This also holds when all targets are equal.

Let $F_i$ be the family of color-$i$ edges violating the threshold for $W_i$. By \eqref{asymdef}, $\nu(F_i)\le s_i$ since each violating edge contributes at least one. In each $F_i$ choose an inclusion-maximal matching $K_i$ and put $Z=\bigcup_i V(K_i)$. An edge in $F_i$ disjoint from $V(K_i)$ could be added to $K_i$. Hence $Z$ meets every violating edge, and
\[
 |Z|\le r\sum_i|K_i|\le r\sum_i s_i=rLu.
\]
The matchings for different colors need not be disjoint. We next adjust the part sizes to $b_i=c_it_i-1$. This is possible because
\[
 \sum_i b_i=\sum_i(t_i-1)+\sum_i(c_i-1)t_i
 =\sum_i(t_i-1)+(r-1)m=n.
\]
Indeed, $|W_i|-b_i=c_iu-s_i$ and these differences sum to zero. Transfer vertices from parts with positive differences to those with negative differences until every part has its prescribed size. Writing $y_+=\max\{y,0\}$, the set $U$ of transferred vertices has size
\[
 |U|=\sum_i(c_iu-s_i)_+\le u\sum_i c_i=Lu.
\]
Denote the resulting parts by $P_i$. If $\chi(e)=i$ and $e$ avoids $Z\cup U$, then $e$ was not violating and none of its vertices moved. Hence $|e\cap P_i|=|e\cap W_i|\ge c_i$.

Keep every edge whose color is still eligible and assign an eligible color to each remaining edge. The resulting coloring $\psi$ is critical, since every color-$i$ matching $K$ satisfies $c_i|K|\le |P_i|=c_it_i-1$. Each changed edge meets $Z\cup U$. Counting the edges through each of these vertices, possibly with repetitions, gives
\[
 \dist(\chi,\psi)\le (|Z|+|U|)\binom{n-1}{r-1}
 \le (r+1)Lu\binom{n-1}{r-1}.
\]
As $\chi$ was arbitrary, this proves the local repair property and the upper bound $O_{r,q}(un^{r-1})$.

\stage{Lower bounds}
In each case below we construct one admissible $\chi$ and bound its distance from every $\psi\in\X$. In the range $g\le Lu$ the trivial upper bound $\F(u)\le\binom nr$ will then suffice.
\stage{Lower bound when $g>Lu$ and the targets differ}
Choose $a,j$ with $t_a=m$ and $t_j<m$. Transfer $u$ vertices from part $a$ to part $j$ in the construction proving the lower bound in \eqref{asymR}. Thus
\[
 |P_a|=rm-1-u,\quad |P_j|=t_j-1+u,\quad
 |P_i|=t_i-1\quad(i\notin\{a,j\}).
\]
The sizes still sum to $n$ and $rm-1-u>0$. Set $c_a=r$ and $c_i=1$ otherwise. Give color $j$ to \emph{every} edge meeting $P_j$ and give each remaining edge any eligible color. Then
\[
 \nu_a\le\left\lfloor\frac{rm-1-u}{r}\right\rfloor\le m-1,\qquad
 \nu_j\le t_j-1+u,\qquad \nu_i\le t_i-1\quad(i\notin\{a,j\}).
\]
This proves admissibility. For any critical $\psi$ take $T_j$ from \eqref{cover}. Put $A=P_j\setminus T_j$ and $B=V\setminus(P_j\cup T_j)$. Then
\[
 |A|\ge |P_j|-|T_j|=u,\qquad
 |B|\ge |P_a|-|T_j|=rm-t_j-u\ge(r-1)m-u.
\]
Each edge formed by one vertex of $A$ and $r-1$ of $B$ has color $j$ in $\chi$ and avoids $T_j$, so it must change color. Its unique vertex in $P_j$ determines the first choice. Thus
\[
 \dist(\chi,\psi)\ge |A|\binom{|B|}{r-1}=\Omega_{r,q}(un^{r-1}).
\]
In fact, counting all edges avoiding $T_j$ but meeting $P_j$ gives the stronger bound
\[
 \dist(\chi,\psi)\ge\binom{n-t_j+1}{r}-\binom{n-t_j+1-u}{r}
 \ge u\binom{n-t_j+1-u}{r-1},
\]
by Pascal's identity. This construction only needs unequal targets and $u\le\rho m$.

\stage{Lower bound for equal targets}
Here $g=\infty$ and $n=Lm-q$. Put $h=m-1+u$ and take $|A|=rh$. The complement has size
\[
 (q-1)(m-1)-r(u-1)-1=(q-1)m+r-q-ru,
\]
which is nonnegative for large $m$ since $r\rho<1/4$, and at most $(q-1)(m-1)$. Split it into $q-1$ parts of size at most $m-1$. Give all edges inside $A$ color one and every other edge the color of a complementary part it meets. Then $\nu_1=h<m+u$ and $\nu_i\le m-1$ for $i\ne1$.

Fix $\psi\in\X$ and let $\mathcal B=\{e\in\binom Ar:\psi(e)\ne1\}$. Each perfect matching of $A$ has $h$ edges, of which at most $m-1$ retain color one. Thus each contains at least $u$ edges of $\mathcal B$. Let $\mathcal M$ denote all such matchings. By symmetry each edge lies in the same number $\lambda$ of them. Counting incidences gives
\[
 \lambda\binom{|A|}{r}=h|\mathcal M|,\qquad \lambda|\mathcal B|\ge u|\mathcal M|.
\]
Equivalently, a uniform $K\in\mathcal M$ contains each fixed edge with probability $h/\binom{|A|}{r}$, so $\mathbb E|K\cap\mathcal B|=h|\mathcal B|/\binom{|A|}{r}\ge u$. Since $|A|=rh\ge rm$, we obtain
\[
 \dist(\chi,\psi)\ge|\mathcal B|\ge\frac{u}{h}\binom{|A|}{r}
 =u\binom{|A|-1}{r-1}=\Omega_{r,q}(un^{r-1}).
\]

Alternatively, since $r$ divides $|A|$, Baranyai's factorization theorem~\cite{Bar} partitions $\binom Ar$ into $\binom{|A|-1}{r-1}$ perfect matchings. Each contains at least $u$ recolored edges, giving the same bound.
\stage{Lower bound when $g\le Lu$}
Choose $a,j$ with $t_a=m$ and $t_j=m-g$. Such a $j$ exists because $g$ is finite. The reason for changing the thresholds is the capacity identity
\[
 \sum_i\bigl(c_i(t_i+u)-1\bigr)
 =n+Lu-\sum_i(c_i-1)(m-t_i).
\]
It follows by expanding $c_it_i=t_i+(c_i-1)m-(c_i-1)(m-t_i)$ and using $\sum_i(c_i-1)=r-1$. Decreasing $c_a$ from $r$ to $r-1$ and increasing $c_j$ from one to two reduces total capacity by exactly $g$. The remaining capacity is at least $n$ precisely when $g\le Lu$.

Accordingly, take $c_a=r-1$, $c_j=2$ and every other threshold one. Their sum is $L$. Assign all the unused capacity to part $a$ by taking $s_a=Lu-g$ and $s_i=0$ otherwise. This maximises the size of $P_j$. With $|P_i|=c_i(t_i+u)-1-s_i$ we obtain
\[
\begin{aligned}
 |P_a|&=(r-1)(m+u)-1-(Lu-g)=(r-1)m-qu+g-1,\\
 |P_j|&=2(t_j+u)-1,\qquad |P_i|=t_i+u-1\quad(i\notin\{a,j\}).
\end{aligned}
\]
Their sum is $n+Lu-g-(Lu-g)=n$. All sizes are positive since $qu\le Lu\le m/4$ and $g\ge1$. This includes $r=2$ and the boundary $g=Lu$, where $s_a=0$.

Choose any eligible coloring $\chi$. For each color-$i$ matching $K$,
\[
 c_i|K|\le |P_i|=c_i(t_i+u)-1-s_i<c_i(t_i+u),
\]
so $\chi$ is admissible. Every $r$-set inside $P_j$ meets $P_j$ in $r\ge2$ vertices and misses every other part. Its only eligible color is $j$. In contrast, for every critical $\psi$ all color-$j$ edges meet the set $T_j$ in \eqref{cover}. Since
\[
 |P_j\setminus T_j|\ge 2(t_j+u)-1-(t_j-1)=m-g+2u\ge 3m/4,
\]
every edge of $\binom{P_j\setminus T_j}{r}$ must change. Thus
\[
 \dist(\chi,\psi)\ge\binom{t_j+2u}{r}\ge\binom{\lfloor3m/4\rfloor}{r}
 =\Omega_{r,q}(n^r).
\]
This lower bound is uniform over $\psi\in\X$ and hence also holds for $\F(u)$.

\stage{Large $u$}
For $u>\rho m$ put $u_0=\lfloor\rho m\rfloor$. For large $m$, $u_0\ge\rho m/2=\Omega_{r,q}(n)$. If $g>Lu_0$, the first lower bound gives $\F(u_0)=\Omega_{r,q}(u_0n^{r-1})=\Omega_{r,q}(n^r)$. Otherwise the second gives the same conclusion. The admissible family increases with $u$, while $\X$ is fixed. Hence
\[
 \Omega_{r,q}(n^r)\le\F(u_0)\le\F(u)\le\binom nr.
\]
As $u=\Theta_{r,q}(n)$, both expressions in \eqref{main} have this order.

\end{proof}
\begin{corollary}
Along any sequence with $m\to\infty$ and $1\le u=o(n)$,
\[
 \F(u)=o(n^r)\quad\Longleftrightarrow\quad g>Lu\text{ eventually}.
\]
\end{corollary}
\begin{proof}
Indeed, in the first case of \eqref{main} the worst proportion of changed edges is $O_{r,q}(u/n)$. If the second case occurs infinitely often, this proportion is bounded below by a positive constant along that subsequence.
\end{proof}

\section{Declaration on the use of generative AI}
Generative AI assisted with the organization and language editing of this manuscript, the integration of the proofs for unequal matching targets and asymmetric stability, and the checking of some arguments. The authors take full responsibility for the mathematical content of the present paper.

\end{document}